\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdftitle={A plaquette infrared bound in three dimensions, uniform in the coupling},pdfauthor={Reperta Laboratory, Jehu Lara}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Var}{Var}
\title{A plaquette infrared bound in three dimensions,\\ uniform in the coupling}
\author{Reperta Laboratory \and Jehu Lara}
\date{Version 1.0, 28 December 2026}
\providecommand{\C}{\mathbb C}
\begin{document}
\maketitle
\begin{abstract}
We consider lattice gauge theory with the Wilson action and gauge group $SU(2)$ or $U(1)$ on a periodic three-dimensional lattice with sides at least $4$. For the plaquettes of one orientation and either direction $j$ of the plaquette, we show that the momentum-space covariance satisfies $S(q)\le C/\sin^2(q_j/2)$ with $C=33\sqrt5/8+1/N<9.8$, for every coupling $\beta>0$ and every size of the lattice. Bounds of this type are not new. For $SU(2)$ in four dimensions, in infinite volume and for $\beta\ge1$, Boiko obtained in November 2026 a bound for all directions and for a different function of the plaquette, with a constant that does not depend on $\beta$. For the plaquette energy itself in the directions of the plaquette, the constants that follow from his work and that of our earlier note grow exponentially in $\beta$. For $SU(2)$ in three dimensions Yates bounded, on 22 December 2026, the equal-time covariance at spatial momenta with both components nonzero, with a constant that does not depend on $\beta$ and a stronger singularity at the axes. In a second paper of that date he bounded the energy from below by the momentum, for infinite-volume states that are reflection positive in diagonal planes, a property that an unrefereed manuscript in a repository of Sussman and Alp\"oge proves for limits of tori. With our earlier note this gives in infinite volume a bound of the order $1/\max_j\sin^2(q_j/2)$ with a constant that decreases in $\beta$; we include the short proof. What the main theorem adds is that it holds on finite periodic lattices, with a small constant that does not depend on $\beta$. With our earlier note and a known argument at small $\beta$, this also gives a bound for all $q\ne0$, in all three directions, with one constant for all $\beta$, which is very large. The reason is an inequality of Rellich type for one link, which holds when the force of the neighbouring plaquettes on the link is at most $\beta$, and in a two-dimensional section only two plaquettes meet at a link. The bound says nothing at zero momentum and does not control small momenta, so it does not imply a mass gap.
\end{abstract}

\medskip
\noindent\fbox{\parbox{0.965\textwidth}{\small\textbf{How this was written and checked.} The statement, proof, programs and text were produced by AI systems under the direction of the second author. Sessions of OpenAI Codex found the argument. A session of Anthropic Claude checked it line by line, tested the inequality for one link numerically, found the proof of Lemma \ref{rellich} without integrals over the ball, and wrote this text. Another session of Claude wrote the proofs in Sections \ref{alldir} and \ref{cone}, which were checked line by line only by the first. \textbf{No person has checked the proofs.} For $SU(2)$, Theorem \ref{main} is proved in Lean~4 with $33\sqrt5/8+1<10.23$ in place of $33\sqrt5/8+1/4$. The case $U(1)$, the constant $33\sqrt5/8+1/N$, the remark on even sides, Theorem \ref{all} and Proposition \ref{conebound} are not in Lean (Section \ref{num}).
}}

\section{Result}
Let $G$ be $U(1)$ or $SU(2)$, regarded as the unit sphere of $\R^N$ with $N=2$ or $N=4$, and write $u\cdot v$ for the scalar product, so that $u\cdot v$ is $\operatorname{Re}(u\bar v)$ or $\frac12\Tr(uv^{-1})$. Let $\Lambda=\prod_{i=1}^3\Z/n_i\Z$ with all $n_i\ge4$. For a plaquette $p$ let $x_p$ be the real part, respectively half the trace, of the product of its four links. The Wilson measure is $Z^{-1}\exp(\beta\sum_px_p)\prod dU$ with $\beta>0$. For an orientation $\mu\nu$ let $x_{\mu\nu}(y)$ be the plaquette based at $y$, and for $q$ in the dual lattice let
\[ S_{\mu\nu}(q)=\frac1{|\Lambda|}\,\E\Big|\sum_{y\in\Lambda}e^{iq\cdot y}\big(x_{\mu\nu}(y)-\E x_{\mu\nu}\big)\Big|^2 . \]

\begin{thm}\label{main}
For all $\beta>0$, all sides $n_i\ge4$, all orientations $\mu\nu$, $j\in\{\mu,\nu\}$ and all $q$ with $q_j\ne0$,
\[ S_{\mu\nu}(q)\le\frac{C}{\sin^2(q_j/2)},\qquad C=\frac{33\sqrt5}8+\frac1N . \]
\end{thm}

For $SU(2)$, $C<9.474$; for $U(1)$, $C<9.724$. If the side transverse to the plaquette is even, $33\sqrt5/8$ can be replaced by $33/4$. The constant is not optimal. At weak coupling $1-x_p$ is expected to be of order $1/\beta$, so $S$ should be of order $1/\beta^2$ there, and the theorem does not see this decay. For the direction outside the plane of the plaquette our earlier note \cite{v1} gives a constant that is explicit and decreases in $\beta$, but it diverges as $\beta\to0$. Section \ref{alldir} treats that direction with one constant for all $\beta$.

\section{The strip}\label{strip}
This section repeats, for $d=3$, the setting of \cite{v1}. By symmetry let $j=\mu=1$ and $\nu=2$, let $n=n_1$ and let $\Sigma$ be a section $y_1=\text{const}$, a two-dimensional torus. Let $\mathcal E$ be the set of its links and
\[ W=\exp\Big(\beta\sum_{p\subset\Sigma}x_p\Big),\qquad w=W^{1/2},\qquad K=\bigotimes_{e\in\mathcal E}K_\beta,\qquad T=wKw, \]
where $K_\beta$ is the operator on $L^2(G)$ with kernel $e^{\beta u\cdot v}$. A plaquette between the sections $t$ and $t+1$ is $u_e\cdot(g_av_eg_b^{-1})$, where $u_e,v_e$ are parallel links in the two sections and $g_a,g_b$ are links of direction $1$. Integrating over the latter projects to gauge-invariant functions, so $Z=\Tr T^n$ on that subspace, to which all traces below are restricted.

The operator $K_\beta$ acts on spherical harmonics of degree $l$ as a number $\lambda_l(\beta)>0$. Let $m_l=\partial_\beta\log\lambda_l$, and let $B_e$ multiply the harmonics of degree $l$ in $u_e$ by $m_l$. One has $0\le m_l\le l/\beta+\beta$ and $\partial_\beta m_l\le1/N$ (\cite{v1}, Section 2). Let $b_e$ be real numbers that vanish unless $e$ has direction $2$, let $H=\sum b_e^2$ and $B=\sum b_eB_e$, and let $M_t$ be the sum of $b_e$ times the plaquette between $t$ and $t+1$ at $e$. Differentiating $K$ in the couplings of one strip once or twice,
\[ c_s:=\E[M_0M_s]\le d_s+\delta_{s,0}\frac HN,\qquad d_s=\frac{\Tr(KB\,W(KW)^{s-1}KB\,W(KW)^{n-s-1})}{\Tr(KW)^n}\quad(1\le s<n), \]
with equality for $s\ne0$, and $d_0=\Tr(KB^2W(KW)^{n-1})/\Tr(KW)^n$. The sequence $d_s$ is convex except at $s=0$, because $T$ is positive, and $\sum_s(2d_s-d_{s-1}-d_{s+1})=0$. This gives, for $\theta\in\frac{2\pi}n\Z$,
\begin{equation}\label{fourier}
\sin^2(\theta/2)\sum_se^{i\theta s}c_s\le d_0-d_1+\frac HN .
\end{equation}
The functions below are smooth and the sums converge absolutely, because $\lambda_l$ decays factorially while $m_l$ grows linearly. It remains to bound $d_0-d_1$.

\begin{prop}\label{key}
$0\le d_0-d_1\le\frac{33\sqrt5}8H$.
\end{prop}

Theorem \ref{main} follows as in \cite{v1}: take for $b_e$ the real and the imaginary part of $|\Sigma|^{-1/2}e^{i(q_2y_2+q_3y_3)}$ at the base point $y$ of the plaquette at $e$. The matrix of the correlations of single plaquettes is real and symmetric in $e,g$ after the sum over $s$, so the two parts add up, and the mean drops out because $q_1\ne0$.

\section{One link}
In this section there is a single link, $B$ is its operator $B_e$, and $x$ is a point of the ball.
Let $F\in\R^N$, $f(x)=F\cdot x$ and $\kappa=\beta^2-|F|^2$. For a continuous function $\rho$ on $G$ put $\varphi=K_\beta\rho$. Then $B\varphi$ is the function $\int(u\cdot v)e^{\beta u\cdot v}\rho(v)\,dv$.

\begin{lem}\label{rellich}
If $|F|\le\beta$, then
\[ \int_Ge^{-2f}(\beta B\varphi-f\varphi)^2\le\int_Ge^{-2f}|\nabla\varphi-\varphi\nabla f|^2+4\beta^2\int_Ge^{-2f}\varphi\,B\varphi+\kappa\int_Ge^{-2f}\varphi^2 . \]
\end{lem}
\begin{proof}
Let $h(x)=\int e^{x\cdot(\beta v-F)}\rho(v)\,dv$ on the closed unit ball $D$ of $\R^N$. On the sphere $h=e^{-f}\varphi$, its normal derivative is $h_r=e^{-f}(\beta B\varphi-f\varphi)$ and its tangential gradient is $e^{-f}(\nabla\varphi-\varphi\nabla f)$. Inside, $\Delta h+2F\cdot\nabla h=\kappa h$, since $|w|^2+2F\cdot w=\kappa$ for $w=\beta v-F$, $|v|=1$. We write $\int_S$ for the integral over the sphere with its usual measure and integrate this equation against $x\cdot\nabla h$ and against $h$. The first gives the identity of Rellich \cite{rel},
\[ \tfrac12\int_S(h_r^2-|\nabla_Sh|^2)+\tfrac{N-2}2\int_D|\nabla h|^2=\int_D\Delta h\,(x\cdot\nabla h)\]
\[=\tfrac\kappa2\int_Sh^2-\tfrac{\kappa N}2\int_Dh^2-2\int_D(F\cdot\nabla h)(x\cdot\nabla h), \]
and the second
\[ \int_D|\nabla h|^2=\int_Sh(h_r+fh)-\kappa\int_Dh^2 . \]
Since $\kappa\ge0$, $N\ge2$ and $|(F\cdot\nabla h)(x\cdot\nabla h)|\le\beta|\nabla h|^2$,
\[ \int_Sh_r^2\le\int_S|\nabla_Sh|^2+\kappa\int_Sh^2+4\beta\int_D|\nabla h|^2\le\int_S|\nabla_Sh|^2+\kappa\int_Sh^2+4\beta\int_Sh(h_r+fh), \]
and $h(h_r+fh)=e^{-2f}\beta\varphi B\varphi$.
\end{proof}

One can avoid the ball: the difference of the two sides for the function $u\mapsto h(ru)$, suitably scaled, vanishes at $r=0$, and three integrations by parts on the sphere show that its derivative in $r$ is nonnegative. For $|F|>\beta$ the inequality is false in general; for fields between $1.3\beta$ and $2\beta$ a numerical test finds violations in most of the random cases (Section \ref{num}).

\begin{lem}\label{onelink}
Let $|F|\le\beta$, let $W=Re^{2f}$ with $R>0$, and let $\psi$ be smooth on $G$. Then
\[ \beta^2\int W^{-1}(B(W\psi))^2\le3\int W|\nabla\psi|^2+6\beta^2\int\psi\,B(W\psi)+3\beta^2\int W\psi^2 . \]
\end{lem}
\begin{proof}
Polynomials in $u$ are dense in $C^2(G)$, they are in the range of $K_\beta$, and $B$ is bounded from $H^1$ to $L^2$. So Lemma \ref{rellich} holds for $\varphi=W\psi$. It reads
\[ \int W^{-1}(\beta B\varphi-f\varphi)^2\le\int W|\nabla\psi+\psi\nabla f|^2+4\beta^2\int\psi B\varphi+\kappa\int W\psi^2 . \]
Use $(x+y)^2\le\frac32x^2+3y^2$ with $x=\beta B\varphi-f\varphi$ and $y=f\varphi$, and $|\nabla\psi+\psi\nabla f|^2\le2|\nabla\psi|^2+2\psi^2|\nabla f|^2$. Since $|\nabla f|^2=|F|^2-f^2$, the terms with $\psi^2$ add up to $3(|F|^2-f^2)+3f^2+\frac32\kappa\le3\beta^2$.
\end{proof}

\section{The section}
\begin{proof}[Proof of Proposition \ref{key}]
By cyclicity $2(d_0-d_1)\Tr(KW)^n=\Tr\big([B,[B,W]]\Theta\big)$ with $\Theta=KW(KW)^{n-2}K$. This operator is positive with a smooth real kernel, so it is a sum with positive weights of projections on smooth real functions $\psi$. We write $\langle\langle\,\cdot\,\rangle\rangle$ for the weighted sum over $\psi$ divided by $\Tr(KW)^n$. In particular $\langle\langle\int W\psi^2\rangle\rangle=1$.

\emph{Step 1.} For each $\psi$, by $2xy-2y^2\le x^2-y^2$,
\[ \langle\psi,[B,[B,W]]\psi\rangle=2\int B(W\psi)\,B\psi-2\int W(B\psi)^2\le\int W^{-1}(B(W\psi))^2-\int W(B\psi)^2 . \]
So $2(d_0-d_1)\le\sum_{e,g}b_eb_gM_{eg}$ with the symmetric matrix
\[ M_{eg}=\Big\langle\Big\langle\int W^{-1}B_e(W\psi)\,B_g(W\psi)-\int W\,B_e\psi\,B_g\psi\Big\rangle\Big\rangle . \]

\emph{Step 2.} $M$ is positive semidefinite, because $d_0\ge d_1$ for every real $b$, by the convexity in Section \ref{strip} at $\theta=0$.

\emph{Step 3.} If no plaquette of $\Sigma$ contains both $e$ and $g$, then $M_{eg}=0$. Indeed $W=AA'$, where $A$ does not depend on $u_e$ and $A'$ does not depend on $u_g$. As $B_e$ and $B_g$ are symmetric and commute,
\[ \int W^{-1}B_e(W\psi)B_g(W\psi)=\int B_e(A'\psi)\,B_g(A\psi)=\int B_g(A'\psi)\,B_e(A\psi)=\int W\,B_g\psi\,B_e\psi . \]

\emph{Step 4.} $M_{ee}\le\frac{33}4$. As a function of $u_e$, $W=Re^{2f}$ with $F=\frac\beta2(s_1+s_2)$, where $s_1,s_2\in G$ come from the two plaquettes of $\Sigma$ that contain $e$. So $|F|\le\beta$, and Lemma \ref{onelink} applies for fixed values of the other links. Let $x$ and $x'$ be the plaquettes at $e$ in two neighbouring strips and $\bar x=\E x$. Translation in direction $1$ takes one strip to the next, so $\E x'=\bar x$ too. By the form of $\Theta$, whose outer factors are $K$,
\[ \Big\langle\Big\langle\int\psi B_e(W\psi)\Big\rangle\Big\rangle=\Big\langle\Big\langle\int W\psi B_e\psi\Big\rangle\Big\rangle=\bar x,\qquad
\Big\langle\Big\langle\int W|\nabla_e\psi|^2\Big\rangle\Big\rangle=\beta^2\,\E(\nabla x\cdot\nabla x')\le\beta^2\,\E(1-x^2), \]
since $|\nabla x|^2=1-x^2$. Moreover $1-x^2\le\frac{25}{16}-\frac32x$, and $\int W(B_e\psi-\frac34\psi)^2\ge0$ gives $\langle\langle\int W(B_e\psi)^2\rangle\rangle\ge\frac32\bar x-\frac9{16}$. Altogether
\[ M_{ee}\le3\Big(\frac{25}{16}-\frac32\bar x\Big)+6\bar x+3-\frac32\bar x+\frac9{16}=\frac{33}4 . \]

\emph{Step 5.} Now $b_e=0$ unless $e$ has direction $2$. Two links of direction $2$ lie in a common plaquette of $\Sigma$ only if they are neighbours in direction $3$. So $M$, restricted to these links, couples only neighbours on cycles of length $n_3\ge4$. Such a cycle has a map to the cycle of length five that takes neighbours to neighbours. Let $\zeta_0,\dots,\zeta_4$ be unit vectors in the plane with $\zeta_k$ at angle $4\pi k/5$. Then neighbours satisfy $\zeta_k\cdot\zeta_{k+1}=-\cos(\pi/5)$. With $\zeta(e)$ the vector at the image of $e$, let $\mathcal D=\sum_eb_e^2M_{ee}$ and $\mathcal O=\sum_{e\ne g}b_eb_gM_{eg}$. By Step 2, applied to the two components of $b_e\zeta(e)$,
\[ 0\le\sum_{e,g}b_eb_g\,\zeta(e)\cdot\zeta(g)\,M_{eg}=\mathcal D-\cos(\pi/5)\,\mathcal O . \]
As $1+1/\cos(\pi/5)=\sqrt5$, we get $\mathcal D+\mathcal O\le\sqrt5\,\mathcal D\le\frac{33\sqrt5}4H$, and Step 1 gives the claim. If $n_3$ is even, the map to an edge gives the factor $2$ in place of $\sqrt5$.
\end{proof}

In dimension $d$ a link of the section lies in $2(d-2)$ of its plaquettes, so for $d\ge4$ the field $F$ can be longer than $\beta$ and Lemma \ref{rellich} is not available. This is the only place where $d=3$ is used in an essential way.

\section{All directions}\label{alldir}
For the direction $j$ outside the plane of the plaquette, \cite{v1} proves $S_{\mu\nu}(q)\le C_\parallel(\beta)/\sin^2(q_j/2)$ with
\[ C_\parallel(\beta)=\frac12\Big[\frac{(1+N/\beta)^4-1}N+\frac4\beta\Big], \]
which decreases in $\beta$ and diverges as $\beta\to0$. At small $\beta$ the classical argument of Dobrushin \cite{dob} fills the gap.

\begin{thm}\label{all}
Let $d=3$ and let all sides be at least $4$. For all $\beta>0$, all orientations $\mu\nu$ and all $q\ne0$,
\[ S_{\mu\nu}(q)\le\frac{C^*}{\max_j\sin^2(q_j/2)},\qquad C^*=5\cdot10^4, \]
where $j$ runs over the three directions.
\end{thm}

\begin{lem}\label{small}
Let $d\ge3$ and $\alpha=6(d-1)\beta/\sqrt N$. If $\alpha<1$, then $S_{\mu\nu}(q)\le\dfrac8{N(1-\alpha)}$ for all $q$, zero included.
\end{lem}
\begin{proof}
Given all other links, a link $u$ has the law $\nu_h$ with density proportional to $e^{h\cdot u}$, where $h=\beta\sum_ps_p$ is a sum over the $2(d-1)$ plaquettes that contain it and $s_p\in G$ is made of the other three links of $p$. The eigenvalues of the covariance of $u$ under $\nu_h$ are $r'(|h|)$ and $r(|h|)/|h|$, where $r=m_0$. The first is at most $1/N$ by the bound on $\partial_\beta m_l$ in Section \ref{strip}, and so is the second, which is the mean of $r'$ over $[0,|h|]$.

Let $g$ be a real function on $G$ with Lipschitz constant $L$ for the distance of $\R^N$. Its variance under $\nu_h$ is at most $\frac12L^2\E|u-u'|^2\le L^2$, with $u,u'$ independent. Differentiating along the segment from $h$ to $h'$,
\[ |\nu_h(g)-\nu_{h'}(g)|\le L\,|h-h'|/\sqrt N . \]
As the sides are at least $4$, two different links have at most one common plaquette, so each link has $6(d-1)$ neighbours, and moving a neighbour from $v$ to $v'$ moves $h$ by at most $\beta|v-v'|$.

For a function $f$ of all links let $L_e(f)$ be its Lipschitz constant in the link $e$, let $|||f|||=\sum_eL_e(f)$, and let $P_ef$ be the conditional expectation of $f$ given the links other than $e$. Then $L_e(P_ef)=0$, and $L_g(P_ef)\le L_g(f)+L_e(f)\beta/\sqrt N$ if $g$ is a neighbour of $e$, without the last term if it is not. So $|||P_ef|||\le|||f|||-(1-\alpha)L_e(f)$. For the average $P$ of $P_e$ over the $M$ links this gives $|||P^kf|||\le(1-(1-\alpha)/M)^k|||f|||$. Since $|P^kf-\E f|\le2\,|||P^kf|||$, since $P$ is self-adjoint in $L^2$ of the Wilson measure, and since Lipschitz functions are dense there, the spectrum of $P$ on the orthogonal complement of the constants lies in $[0,1-(1-\alpha)/M]$. Hence
\[ \Var f\le\frac1{1-\alpha}\sum_e\E\,\Var(f\,|\,\text{links other than }e), \]
also for complex $f$. Take $f=\sum_ye^{iq\cdot y}x_{\mu\nu}(y)$. A link of direction $\mu$ or $\nu$ is in two of these plaquettes, so $f$ depends on it through $u\cdot w$ with $w\in\C^N$, $|w|\le2$, and its conditional variance is at most $4/N$. There are $2|\Lambda|$ such links, and the other links do not enter. So $|\Lambda|S_{\mu\nu}(q)\le8|\Lambda|/(N(1-\alpha))$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{all}]
Let $j$ be a direction where $\sin^2(q_j/2)$ is largest. If $j\in\{\mu,\nu\}$, use Theorem \ref{main}. Otherwise let $\beta_0=\sqrt N/12$, the value where $\alpha=1$. If $1-\beta/\beta_0\ge8/(NC^*)$, Lemma \ref{small} gives $S_{\mu\nu}(q)\le C^*$. If not, $\beta>(1-10^{-4})\beta_0$, and as $C_\parallel(\beta_0)<48\,850$ for both groups, $C_\parallel(\beta)\le(1-10^{-4})^{-4}C_\parallel(\beta_0)<C^*$.
\end{proof}

The constant is of no practical use. The theorem says only that there is one constant for all $\beta$, all sizes and all $q\ne0$. In dimension $d\ge4$ the argument does not apply, because Theorem \ref{main} is missing there.

\section{Infinite volume}\label{cone}
In infinite volume, and under a condition on the state, a bound of the same type follows from \cite{v1} and a theorem of Yates \cite{yatesloop}, without the rest of this note and in every dimension $d\ge3$. The condition is reflection positivity in the diagonal planes $x_a=\pm x_b$ for all pairs of directions. Yates proves, for $SU(2)$ and $d=3$, that it gives $\sinh(E/2)\ge|\sin(k_i/2)|$ for the energy $E$ and each component $k_i$ of the momentum of every state made by local gauge-invariant functions. He remarks that the argument holds for every translation-invariant lattice model with a positive transfer matrix and this property. An earlier manuscript in a repository of Sussman and Alp\"oge \cite{sa}, written largely by a language model and called tentative by them, has the same inequality with a proof (its Proposition IV-30-32) that we went through; it uses neither the group nor the dimension.

\begin{prop}\label{conebound}
Let $d\ge3$, $\beta>0$, and consider a limit of the Wilson measures on tori whose sides tend to infinity. Suppose that it has the symmetries of the lattice and satisfies the condition. Then the spectral measure of the plaquettes of one orientation is $a\,\delta_0+g\,dq$ with $a\ge0$ and
\[ 0\le g(q)\le\frac1{(2\pi)^d}\,\Big(1+\frac{\sqrt2}2\Big)\frac{C_\parallel(\beta)}{\max_j\sin^2(q_j/2)}, \]
where $j$ runs over all directions.
\end{prop}
\begin{proof}
Take as time a direction outside the plane of the plaquette. Let $k$ be the other components of the momentum, $\lambda=e^{-E}\in[0,1]$, and $m$ the joint spectral measure of $(\lambda,k)$ for one centred plaquette. For a real or complex combination $F$ of plaquettes of one time slice with coefficients $b$, \cite{v1} proves $\E|F_0|^2-\E\bar F_0F_1\le C_\parallel\sum|b|^2$ on every torus. In the limit $\int|\hat b(k)|^2(1-\lambda)\,dm\le C_\parallel\sum|b|^2$, so the projection of $(1-\lambda)m$ to $k$ has a density of at most $(2\pi)^{1-d}C_\parallel$. In particular $k=0$ has no mass with $\lambda<1$. By the theorem of Yates $\lambda=1$ only occurs at $k=0$; this is the point mass. For $\lambda<1$ the sum over the time separations gives the factor
\[ \frac{1-\lambda^2}{|1-\lambda e^{i\omega}|^2}=(1-\lambda)\,\frac{1+\lambda}{|1-\lambda e^{i\omega}|^2},\qquad |1-\lambda e^{i\omega}|^2=(1-\lambda)^2+4\lambda\sin^2(\omega/2)\ge(1+\lambda)^2\sin^2(\omega/2). \]
So the last quotient is at most $1/\sin^2(\omega/2)$. Let $s=\max_i|\sin(k_i/2)|>0$. The quotient is also at most $(1+\lambda)/(1-\lambda)^2$, which decreases in $E$. At the least possible value, $\sinh(E/2)=s$, it equals
\[ \frac{e^E+1}{4s^2}=\frac{1+(s+\sqrt{1+s^2})^2}{4s^2}\le\frac1{s^2}\Big(1+\frac{\sqrt2}2\Big). \]
The two estimates give the claim.
\end{proof}

The same manuscript proves the condition for $SU(2)$ and $d=3$: every Gibbs state that is invariant under a lattice of translations of finite index is reflection positive in the diagonal planes and has the symmetries of the lattice (its Proposition IV-54-17). This includes all limits of tori. We read that proof with the statements it rests on and found no gap, and we did not find a step that needs $SU(2)$ or $d=3$ beyond the values of constants: it uses that the kernel $e^{\beta u\cdot v}$ is positive and injective, invariance under gauge transformations, and that the boundary of a large box is small compared with its volume. The manuscript has not been refereed, and the extension to $U(1)$ and $d\ge4$ is only our reading. If it is right, Proposition \ref{conebound} holds for every limit of tori.

So Theorem \ref{main} adds little in infinite volume. The constant $(1+\sqrt2/2)C_\parallel(\beta)$ is smaller than that of Theorem \ref{main} for $\beta>2.66$ if $G=SU(2)$ and for $\beta>1.83$ if $G=U(1)$, and it covers all directions. What Theorem \ref{main} has of its own is that it holds on every finite periodic lattice, where the diagonal planes do not cut the torus in two halves. In infinite volume it improves the constant only at intermediate $\beta$, since Lemma \ref{small} is better for $\beta\le0.13$ if $G=SU(2)$ and for $\beta\le0.06$ if $G=U(1)$.

\section{What the bound does not give}
Theorem \ref{main} is empty at $q_j=0$ for both directions of the plaquette, and Theorem \ref{all} is empty at $q=0$. They allow $S(q)$ to grow like $|q|^{-2}$ at small $q$, so they do not control the correlations at large distance. They give no mass gap and no rate of decay in position space. They are in lattice units, and say nothing about a continuum limit.

\section{Earlier work}\label{earlier}
Infrared bounds from reflection positivity are due to Fr\"ohlich, Simon and Spencer \cite{fss}, and their form with a double commutator to Dyson, Lieb and Simon \cite{dls}. Borgs and Seiler \cite{bs} used the transfer matrix in a spatial direction and the double commutator with a Polyakov loop. Brydges, Fr\"ohlich and Seiler \cite{bfs} proved infrared bounds for the field strength, and Gross \cite{gross} proved that $U(1)$ lattice gauge theory in three dimensions converges to the free electromagnetic field.

\textbf{Boiko \cite{boiko}} proved, a month before our note \cite{v1}, momentum-space bounds for functions of one plaquette for $SU(2)$ in four dimensions, for all directions including those of the plaquette, with a closely related mechanism: for the plaquette energy the insertion is a multiplier in the degree, and the inverse form of the transfer operator is bounded by a matrix of neighbouring links. His theorems are for $\beta\ge1$ and infinite volume, with constants that are not given as numbers. Version 1.0 of \cite{v1} did not cite this work, which we did not know. Write $w$ for the plaquette energy. For $Y=3w-\beta(1-w^2)$ his constant does not depend on $\beta$ in any direction; \cite{v1} has no bound for this function. In the directions of the plaquette he also bounds a remainder $R=(\beta-\frac32)-\beta w+\frac12Y$ with a constant that grows exponentially in $\beta$. A bound for $w$ follows by combining the two; this combination is ours, and its constant grows exponentially, like that of \cite{v1}. What \cite{v1} adds are explicit constants, finite lattices, also with odd sides, $U(1)$ and other dimensions. We read \cite{boiko} in extracted text, not in the original file, and did not check its proofs.

In three dimensions Yates \cite{yates1,yates2,yates3} compares $SU(2)$ plaquettes at weak coupling with Gaussian variables. In \cite{yatesband} he proves for $SU(2)$, at every coupling and on square slices of even side at least $8$, that the equal-time covariance of the plaquette at spatial momentum $k$ is at most $57\sin^{-4}(k_1/2)\sin^{-4}(k_2/2)$ if both components are nonzero. The constant does not depend on the coupling. The proof takes second differences in the two spatial directions and uses the transfer matrix in the direction of the larger separation. The same argument, with differences in all directions, gives a bound for $S_{\mu\nu}(q)$ that is uniform in $\beta$ when no component of $q$ is zero, with higher powers of $1/\sin^2(q_i/2)$ in every direction. We do not prove this here. Theorem \ref{main} differs in that it involves one component only, holds on the axes and has the power $\sin^{-2}$; Theorem \ref{all} holds for every $q\ne0$ with that power. His lower bound of the energy by the momentum \cite{yatesloop}, which, as he notes, the earlier manuscript \cite{sa} claims with a different proof, gives more in infinite volume: with \cite{v1} it leads to Proposition \ref{conebound}, which has the same power and holds on the axes. So neither the power, nor the axes, nor a constant that does not grow with $\beta$ is special to Theorem \ref{main}; what is left to it are finite lattices, and a better constant at intermediate $\beta$. We did not find this combination stated. The second part of \cite{sa} has a section on infrared bounds for averages of the action density over cubes in the continuum, under hypotheses of its own; we read only its beginning, and it does not concern $S_{\mu\nu}(q)$ on the lattice. We read \cite{yatesband,yatesloop} in extracted text and the other three in abstract, and did not check their proofs. For $SU(2)$ in three dimensions Francescato \cite{fran} states a mass gap for $0<\beta\le2$ by a computer-assisted proof, which is a different and, in that range, stronger statement. Shen \cite{shen} proves one when one of the three couplings is arbitrary and the other two are small. For $U(1)$ in three dimensions with the Villain action, G\"opfert and Mack \cite{gm} prove that the string tension is positive at every coupling, and Tomar \cite{tomar} announced in November 2026 an area law at every coupling for the Wilson action. We searched on 27 and 28 December 2026 in general and academic web search, Zenodo, arXiv and the Hexagon catalogue and did not find Theorem \ref{main} or Theorem \ref{all}, or Lemma \ref{rellich} used in this way. That we did not find it does not prove that it is new.

\section{Computer checks}\label{num}
The program \texttt{anc/check\_3d.py} tests Lemma \ref{rellich} and the steps of Section 4. If $\rho$ is a combination of point masses, both sides of the lemma are quadratic forms in the weights with entries in closed form. For each of the two groups the difference is positive semidefinite, up to rounding, in $3000$ random cases with $|F|\le\beta$, half of them with equality. As a control, with $1.3\beta\le|F|\le2\beta$ it fails in $1495$ of $1500$ cases for $U(1)$ and in $1353$ of $1500$ for $SU(2)$. The program also computes the matrix $M$ for a cycle of four or five $U(1)$ links in which neighbours share a face, truncated in the degree, and compares it with Steps 1 to 5. These are tests of formulas in small cases, not a proof.

\textbf{Lean.} The Lean~4 proof, over Mathlib v4.27.0, is for $SU(2)$ only. The theorem \texttt{plaquette\_bound\_3d} says
\[ S_{\mu\nu}(q)\le\Big(\frac{33\sqrt5}8+1\Big)\frac1{\sin^2(q_j/2)} \]
for all $\beta>0$, all sides at least $4$, all orientations $\mu\nu$, $j\in\{\mu,\nu\}$ and all $q$ in the dual lattice with $\sin(q_j/2)\ne0$, with $S_{\mu\nu}(q)$ centred as above. The group, the lattice, the weight, the plaquette and $S$ are defined in \texttt{MD27/AStatement.lean} and \texttt{MD27/A7Target.lean}, which use only Mathlib. The last term is $1$ and not $1/4$ because $x^2$ is bounded by $1$ there. The inequality of Lemma \ref{rellich} is proved without the ball, and the operators are treated through their kernels. Lean reports only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Not in Lean: $U(1)$, the constant $33\sqrt5/8+1/N$, the remark on even sides, Theorem \ref{all} and Proposition \ref{conebound}. The files are in \texttt{anc/lean}; \texttt{anc/README.md} says how to compile them and where we would attack the result first.

\end{document}